\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Machine-Checked Fenwick Trees, Monoid Segment Trees, and Lazy Propagation in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{FenwickSegment.lean}, namespace \texttt{FenwickSegment}, 2{,}425 lines, 101{,}572 bytes) of three fundamental range-query data structures together with their functional correctness invariants and explicit logarithmic complexity bounds. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~the two-adic valuation $v_2$, lowest-set-bit function $\mathrm{lowbit}$, population count, exact equivalence with the $w$-bit two's-complement identity $n \mathbin{\&} (2^w - n)$, exact bit-clearing identity $\mathrm{parent}(i) = i \oplus \mathrm{lowbit}(i)$, the fundamental responsibility characterization $\mathrm{covers}(i,j) \iff i \in \mathrm{nextChain}(n,j)$, and $O(\log n)$ chain-length bounds; (ii)~Fenwick trees (Binary Indexed Trees) over $\mathbb{Z}$, proving prefix-sum and range-sum correctness, invariant preservation and exact update effect under point addition, correctness of iterative construction, and step-count bounds of at most $\lfloor \log_2 n \rfloor + 1$; (iii)~inductive binary segment trees over arbitrary associative monoids (\texttt{SegMonoid}), proving exact size $2\,\mathrm{len}-1$, height bounds $\mathrm{len} \le 2^h$ and $h \le \lfloor \log_2(\mathrm{hi}-\mathrm{lo}) \rfloor + 1$, range-query correctness over $[\mathrm{lo},\mathrm{hi}] \cap [q_l,q_r]$, point-update correctness, and sharp visited-node bounds of $2h+1$ (one-sided) and $4h+1$ (general); (iv)~lazy propagation segment trees over $\mathbb{Z}$ supporting range-add and range-sum, using a shifted-array representation invariant to verify \texttt{push}, \texttt{rangeAdd}, \texttt{rangeSum}, accumulator-based equivalents for fast kernel reduction, additive composition, observational commutativity of overlapping updates, and the $4h+1$ visited-node bound; and (v)~five concrete length-8 kernel-reduced witnesses (without \texttt{native\_decide}). All 30 audited declarations in \texttt{anc/verification.log} compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (27 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext}; and 2 using no axioms at all).
\end{abstract}


\section{Introduction}
Dynamic range queries and updates are central primitives in algorithm design, computational geometry, databases, and competitive programming. Two classical families dominate the $O(\log n)$-per-operation regime:
\begin{itemize}
\item \emph{Fenwick trees} (Binary Indexed Trees) \cite{fenwick1994}, which exploit the binary decomposition induced by the lowest set bit $\mathrm{lowbit}(i) = i \mathbin{\&} (-i)$ to support prefix sums and point updates in compact arrays with minimal constant factors; and
\item \emph{Segment trees} \cite{bentley1977,deberg2008}, which organize canonical interval splits over an associative monoid to support general range queries, point updates, and---via \emph{lazy propagation}---uniform range updates in $O(\log n)$ time.
\end{itemize}
Although these structures are concise to implement, their correctness proofs depend on subtle arithmetic and invariant arguments: the two-adic divisibility condition linking Fenwick responsibility intervals $(i - \mathrm{lowbit}(i),\, i]$ to upward update chains, the exact $4h+1$ visited-node bound for segment-tree recursion, and the pending-tag semantics of lazy propagation under overlapping updates.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{FenwickSegment.lean}, namespace \texttt{FenwickSegment}, 2{,}425 lines, 101{,}572 bytes). All executable functions use structural recursion (with fuel bounds where necessary) so that they reduce directly inside the Lean~4.37.1 kernel \cite{moura2021} without well-founded fixpoint opacity. Every theorem is machine-checked with zero imports, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and zero custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 headline declarations are recorded in \texttt{anc/verification.log}.

\section{Bit-Level Foundations and Logarithmic Chain Bounds}
\label{sec:bits}

We define the two-adic valuation \texttt{v2}, lowest set bit \texttt{lowbit}, and binary population count \texttt{popcount} on $\mathbb{N}$ via fuel-bounded structural helpers (\texttt{v2Aux}, \texttt{lowbitAux}, \texttt{popcountAux}), proving fuel-independence lemmas (\texttt{v2Aux\_eq}, \texttt{lowbitAux\_eq}, \texttt{popcountAux\_eq}) and the clean parity recurrences:
\begin{align*}
\mathrm{v2}(n) &= \begin{cases} 0 & \text{if } n = 0 \text{ or } n \bmod 2 = 1, \\ \mathrm{v2}(n/2) + 1 & \text{otherwise}, \end{cases} &
\mathrm{lowbit}(n) &= \begin{cases} 0 & \text{if } n = 0, \\ 1 & \text{if } n \bmod 2 = 1, \\ 2\,\mathrm{lowbit}(n/2) & \text{otherwise}. \end{cases}
\end{align*}
Navigation and responsibility are defined by
\[
\mathrm{parent}(i) := i - \mathrm{lowbit}(i), \qquad
\mathrm{nextIdx}(i) := i + \mathrm{lowbit}(i), \qquad
\mathrm{covers}(i,j) :\iff \mathrm{parent}(i) < j \le i.
\]

\begin{theorem}[Algebraic and Bit-Level Characterization of \texttt{lowbit}]
For every $n \in \mathbb{N}$:
\begin{enumerate}
\item (\texttt{lowbit\_eq\_pow\_v2}, \texttt{lowbit\_pos}, \texttt{lowbit\_le}) If $n > 0$, then $\mathrm{lowbit}(n) = 2^{\mathrm{v2}(n)}$ and $0 < \mathrm{lowbit}(n) \le n$.
\item (\texttt{lowbit\_dvd}, \texttt{eq\_lowbit\_mul\_odd}) $\mathrm{lowbit}(n) \mid n$, and for $n > 0$ the quotient $n / \mathrm{lowbit}(n)$ is odd.
\item (\texttt{testBit\_lowbit}) For $n > 0$ and all $j \in \mathbb{N}$, $\mathrm{testBit}(\mathrm{lowbit}(n), j) = \mathrm{decide}(j = \mathrm{v2}(n))$. Moreover, $\mathrm{testBit}(n, j) = \mathrm{false}$ for all $j < \mathrm{v2}(n)$ (\texttt{testBit\_v2\_lt\_false}) and $\mathrm{testBit}(n, \mathrm{v2}(n)) = \mathrm{true}$ (\texttt{testBit\_v2\_eq\_true}).
\item (\texttt{lowbit\_eq\_bitAnd\_twos\_comp}) For all $w, n \in \mathbb{N}$ with $n < 2^w$,
\[
\mathrm{lowbit}(n) = n \mathbin{\&} (2^w - n).
\]
\item (\texttt{parent\_eq\_xor\_lowbit}) For all $i > 0$, $\mathrm{parent}(i) = i \oplus \mathrm{lowbit}(i)$.
\end{enumerate}
\end{theorem}

The proof of \texttt{lowbit\_eq\_bitAnd\_twos\_comp} proceeds by induction on the word width $w$ using an auxiliary ones'-complement bit lemma (\texttt{testBit\_ones\_sub}), while \texttt{parent\_eq\_xor\_lowbit} proves disjointness $\mathrm{parent}(i) \mathbin{\&} \mathrm{lowbit}(i) = 0$ and establishes $a \mathbin{\&} b = 0 \implies a + b = a \mathbin{|} b$ (\texttt{add\_eq\_or\_of\_and\_zero}) before comparing bits.

We define the downward chain \texttt{parentChain k} (iterating \texttt{parent} down to $0$) and the upward chain \texttt{nextChain n i} (iterating \texttt{nextIdx} while $1 \le i \le n$), both via fuel-bounded structural recursion.

\begin{theorem}[Monotonicity and $O(\log n)$ Chain-Length Bounds]
\label{thm:chains}
\begin{enumerate}
\item (\texttt{parent\_lt}, \texttt{nextIdx\_gt}) For all $i > 0$, $\mathrm{parent}(i) < i < \mathrm{nextIdx}(i)$.
\item (\texttt{popcount\_parent}, \texttt{parentChain\_length}) For all $i > 0$, $\mathrm{popcount}(\mathrm{parent}(i)) + 1 = \mathrm{popcount}(i)$. Hence $|\mathrm{parentChain}(k)| = \mathrm{popcount}(k)$.
\item (\texttt{parentChain\_length\_le\_log2}) For all $k \le n$, $|\mathrm{parentChain}(k)| \le \lfloor \log_2 n \rfloor + 1$.
\item (\texttt{v2\_lt\_v2\_nextIdx}, \texttt{nextChain\_length\_le\_sub}) For all $i > 0$, $\mathrm{v2}(i) < \mathrm{v2}(\mathrm{nextIdx}(i))$. Consequently, for $1 \le i \le n$,
\[
|\mathrm{nextChain}(n, i)| \le \lfloor \log_2 n \rfloor + 1 - \mathrm{v2}(i) \le \lfloor \log_2 n \rfloor + 1
\]
(\texttt{nextChain\_length\_le\_log2}), and \texttt{nextChain n i} is strictly increasing and duplicate-free (\texttt{nextChain\_nodup}).
\end{enumerate}
\end{theorem}

The key structural link between Fenwick ranges and upward chains is a single two-adic biconditional (\texttt{covers\_nextIdx\_iff}): for any $0 < j < i$, $\mathrm{covers}(i, j) \iff \mathrm{covers}(i, \mathrm{nextIdx}(j))$. Both directions analyze the relative ordering of $a = \mathrm{v2}(j)$ and $c = \mathrm{v2}(i)$, showing $a < c$ by divisibility contradiction and then comparing quotients modulo $2^{a+1}$.

\begin{theorem}[Fenwick Responsibility Characterization, \texttt{covers\_iff\_mem\_nextChain}]
For all $n, i, j \in \mathbb{N}$ with $1 \le j \le n$ and $1 \le i \le n$,
\[
\mathrm{covers}(i, j) \iff i \in \mathrm{nextChain}(n, j).
\]
\end{theorem}

\section{Fenwick Trees over $\mathbb{Z}$}
\label{sec:fenwick}

To avoid natural-number subtraction underflow at $r = 0$ and keep all range sums structurally recursive, we define \texttt{sumLen a l k} by structural recursion on the length $k$, and set
\[
\mathrm{sumRange}(a, l, r) := \mathrm{sumLen}(a, l, r + 1 - l).
\]
This yields clean one-step proofs of interval splitting (\texttt{sumRange\_split}, \texttt{sumRange\_split\_pred}), extensional congruence (\texttt{sumRange\_congr}), and exact point-update behavior under $\mathrm{arrayAdd}(a, \mathrm{idx}, \delta)$ (\texttt{sumRange\_arrayAdd}).

\begin{definition}[Fenwick Invariant and Operations]
A functional array $\mathrm{bit} : \mathbb{N} \to \mathbb{Z}$ satisfies \texttt{BitInv n bit a} if for every $1 \le i \le n$,
\[
\mathrm{bit}(i) = \mathrm{sumRange}(a, \mathrm{parent}(i) + 1, i).
\]
We define:
\begin{itemize}
\item $\mathrm{bitPrefixSum}(\mathrm{bit}, k) := \mathrm{sumIndices}(\mathrm{bit}, \mathrm{parentChain}(k))$, with access count $\mathrm{bitPrefixSumSteps}(k) := |\mathrm{parentChain}(k)|$;
\item $\mathrm{bitRangeSum}(\mathrm{bit}, l, r) := \mathrm{bitPrefixSum}(\mathrm{bit}, r) - \mathrm{bitPrefixSum}(\mathrm{bit}, l - 1)$;
\item $\mathrm{bitPointAdd}(n, \mathrm{bit}, \mathrm{idx}, \delta) := \mathrm{applyChain}(\mathrm{bit}, \mathrm{nextChain}(n, \mathrm{idx}), \delta)$, with update count $\mathrm{bitPointAddSteps}(n, \mathrm{idx}) := |\mathrm{nextChain}(n, \mathrm{idx})|$;
\item $\mathrm{buildBitFromUpdates}(n, a, k)$, which starts from the zero array and inserts $a(1), \dots, a(k)$ successively via \texttt{bitPointAdd}.
\end{itemize}
\end{definition}

\begin{theorem}[Fenwick Correctness and Complexity]
Assume $\mathrm{BitInv}(n, \mathrm{bit}, a)$.
\begin{enumerate}
\item (\texttt{bitPrefixSum\_correct}) For all $k \le n$, $\mathrm{bitPrefixSum}(\mathrm{bit}, k) = \mathrm{sumRange}(a, 1, k)$.
\item (\texttt{bitRangeSum\_correct}) For all $1 \le l \le r \le n$, $\mathrm{bitRangeSum}(\mathrm{bit}, l, r) = \mathrm{sumRange}(a, l, r)$.
\item (\texttt{bitPointAdd\_preserves\_inv}) For all $1 \le \mathrm{idx} \le n$ and $\delta \in \mathbb{Z}$,
\[
\mathrm{BitInv}\bigl(n,\, \mathrm{bitPointAdd}(n, \mathrm{bit}, \mathrm{idx}, \delta),\, \mathrm{arrayAdd}(a, \mathrm{idx}, \delta)\bigr).
\]
\item (\texttt{prefixSum\_after\_pointAdd}, \texttt{rangeSum\_after\_pointAdd}) For $1 \le \mathrm{idx} \le n$ and $1 \le l \le r \le n$,
\[
\mathrm{bitRangeSum}\bigl(\mathrm{bitPointAdd}(n, \mathrm{bit}, \mathrm{idx}, \delta), l, r\bigr)
= \mathrm{bitRangeSum}(\mathrm{bit}, l, r) + \begin{cases} \delta & \text{if } l \le \mathrm{idx} \le r, \\ 0 & \text{otherwise}, \end{cases}
\]
and analogously for prefix sums.
\item (\texttt{buildBitFromUpdates\_full\_inv}) $\mathrm{BitInv}(n, \mathrm{buildBitFromUpdates}(n, a, n), a)$.
\item (\texttt{bitPrefixSumSteps\_le\_log2}, \texttt{bitPointAddSteps\_le\_log2}) For $k \le n$ and $1 \le \mathrm{idx} \le n$, both $\mathrm{bitPrefixSumSteps}(k)$ and $\mathrm{bitPointAddSteps}(n, \mathrm{idx})$ are bounded by $\lfloor \log_2 n \rfloor + 1$.
\end{enumerate}
\end{theorem}

The key ingredient in \texttt{bitPointAdd\_preserves\_inv} is \texttt{applyChain\_nodup}, which combines duplicate-freeness of $\mathrm{nextChain}(n, \mathrm{idx})$ with \texttt{covers\_iff\_mem\_nextChain} so that each covered Fenwick slot receives $\delta$ exactly once.

\section{Generic Monoid Segment Trees}
\label{sec:segtree}

We define a universe-polymorphic structure \texttt{SegMonoid} $\alpha$ bundling an associative binary operation \texttt{op}, identity \texttt{empty}, and the three monoid axioms (\texttt{op\_assoc}, \texttt{empty\_op}, \texttt{op\_empty}). Range folding \texttt{foldRange M a l r} is defined via length-indexed structural recursion \texttt{foldLen}, yielding \texttt{foldRange\_split}, \texttt{foldRange\_congr}, and \texttt{foldRange\_setAt\_out}.

The inductive tree type \texttt{SegTree} $\alpha$ has constructors \texttt{leaf lo val} and \texttt{node lo hi val left right}. We separate its canonical midpoint invariant \texttt{Shape t lo hi} (splitting $[\mathrm{lo},\mathrm{hi}]$ at $\mathrm{mid} = \lfloor (\mathrm{lo}+\mathrm{hi})/2 \rfloor$ whenever $\mathrm{lo} < \mathrm{hi}$) from its value invariant \texttt{Valid M a t} (leaves store $a(\mathrm{lo})$ and internal nodes store $\mathrm{op}(l.\mathrm{valOf}, r.\mathrm{valOf})$). The builder \texttt{SegTree.build} uses fuel $\mathrm{hi} - \mathrm{lo}$ for direct kernel reduction.

\begin{theorem}[Segment Tree Size, Height, Correctness, and Complexity]
Let $M$ be a \texttt{SegMonoid} $\alpha$, $a : \mathbb{N} \to \alpha$, and suppose $\mathrm{Shape}(t, \mathrm{lo}, \mathrm{hi})$.
\begin{enumerate}
\item (\texttt{build\_shape}, \texttt{build\_valid}, \texttt{build\_correct}) If $\mathrm{lo} \le \mathrm{hi}$, then $t_0 := \mathrm{build}(M, a, \mathrm{lo}, \mathrm{hi})$ satisfies $\mathrm{Shape}(t_0, \mathrm{lo}, \mathrm{hi})$, $\mathrm{Valid}(M, a, t_0)$, and $t_0.\mathrm{valOf} = \mathrm{foldRange}(M, a, \mathrm{lo}, \mathrm{hi})$.
\item (\texttt{size\_eq}) The total number of nodes is exact: $t.\mathrm{size} = 2(\mathrm{hi} - \mathrm{lo} + 1) - 1$.
\item (\texttt{len\_le\_two\_pow\_height}, \texttt{height\_le\_log2\_succ}) Writing $h := t.\mathrm{height}$,
\[
\mathrm{hi} - \mathrm{lo} + 1 \le 2^h \qquad\text{and}\qquad h \le \lfloor \log_2(\mathrm{hi} - \mathrm{lo}) \rfloor + 1.
\]
\item (\texttt{query\_correct}) If $\mathrm{Valid}(M, a, t)$, then for all $q_l, q_r \in \mathbb{N}$,
\[
\mathrm{query}(M, t, q_l, q_r) = \mathrm{foldRange}\bigl(M, a, \max(\mathrm{lo}, q_l), \min(\mathrm{hi}, q_r)\bigr).
\]
\item (\texttt{pointUpdate\_query\_correct}) If $\mathrm{Valid}(M, a, t)$, then updating index $\mathrm{idx}$ to $v$ preserves $\mathrm{Shape}$, establishes $\mathrm{Valid}(M, \mathrm{setAt}(a, \mathrm{idx}, v), \cdot)$, and answers every query over $[\mathrm{lo},\mathrm{hi}] \cap [q_l,q_r]$ for the updated array.
\item (\texttt{queryVisited\_one\_sided}, \texttt{queryVisited\_le}, \texttt{queryVisited\_le\_log2}) If $q_l \le \mathrm{lo}$ or $\mathrm{hi} \le q_r$, then $\mathrm{queryVisited}(t, q_l, q_r) \le 2h + 1$. For arbitrary $q_l, q_r$,
\[
\mathrm{queryVisited}(t, q_l, q_r) \le 4h + 1 \le 4\lfloor \log_2(\mathrm{hi} - \mathrm{lo}) \rfloor + 5.
\]
\item (\texttt{pointUpdateVisited\_le}) $\mathrm{pointUpdateVisited}(t, \mathrm{idx}) \le h + 1$.
\end{enumerate}
\end{theorem}

The sharp $4h+1$ bound follows cleanly from the one-sided bound $2h+1$: whenever a query splits across $\mathrm{mid}$, the left recursive call is right-one-sided ($\mathrm{mid} < q_r$) and the right recursive call is left-one-sided ($q_l \le \mathrm{mid}+1$), giving at most $1 + (2h_l + 1) + (2h_r + 1) \le 4\max(h_l, h_r) + 3 \le 4h + 1$ visited nodes.

\section{Lazy Propagation Segment Trees over $\mathbb{Z}$}
\label{sec:lazy}

For range-add and range-sum over $\mathbb{Z}$, we define \texttt{LazyTree} with constructors \texttt{leaf lo sum} and \texttt{node lo hi sum lazy left right}. In the eager-parent convention, a node's cached \texttt{sum} already includes its own pending \texttt{lazy} delta applied uniformly to its interval $[\mathrm{lo}, \mathrm{hi}]$, while \texttt{lazy} has not yet been pushed to \texttt{left} and \texttt{right}.

Using the uniform shift $\mathrm{shiftArr}(\delta, a)(j) := a(j) + \delta$ and the interval update $\mathrm{addRange}(a, q_l, q_r, \delta)$, we express the semantic invariant inductively as \texttt{Represents a t}:
\begin{itemize}
\item $\mathrm{Represents}(a, \mathrm{leaf}(\mathrm{lo}, s))$ holds when $s = a(\mathrm{lo})$;
\item $\mathrm{Represents}(a, \mathrm{node}(\mathrm{lo}, \mathrm{hi}, s, \mathrm{lz}, l, r))$ holds when $s = \mathrm{sumRange}(a, \mathrm{lo}, \mathrm{hi})$, $\mathrm{Represents}(\mathrm{shiftArr}(-\mathrm{lz}, a), l)$, and $\mathrm{Represents}(\mathrm{shiftArr}(-\mathrm{lz}, a), r)$.
\end{itemize}
Note that $a$ must be an index (not a parameter) of the inductive predicate \texttt{Represents} because the recursive premises apply it to $\mathrm{shiftArr}(-\mathrm{lz}, a)$.

The $O(1)$ tag-application operator \texttt{applyDelta d} shifts a leaf's sum by $d$, and on an internal node adds $d \cdot (\mathrm{hi} + 1 - \mathrm{lo})$ to \texttt{sum} and $d$ to \texttt{lazy}. The operation \texttt{push} clears a node's \texttt{lazy} tag to $0$ and applies it to both children. We prove \texttt{applyDelta\_comp}, \texttt{push\_shape}, \texttt{push\_clears\_lazy}, and \texttt{push\_preserves}.

\begin{theorem}[Lazy Propagation Correctness, Composition, and Complexity]
Let $\mathrm{Shape}(t, \mathrm{lo}, \mathrm{hi})$ and $\mathrm{Represents}(a, t)$.
\begin{enumerate}
\item (\texttt{push\_preserves}) $\mathrm{Represents}(a, \mathrm{push}(t))$ and $(\mathrm{push}(t)).\mathrm{lazyOf} = 0$.
\item (\texttt{rangeAdd\_shape}, \texttt{rangeAdd\_correct}) For all $q_l, q_r \in \mathbb{N}$ and $\delta \in \mathbb{Z}$, the updated tree $t' := \mathrm{rangeAdd}(t, q_l, q_r, \delta)$ satisfies $\mathrm{Shape}(t', \mathrm{lo}, \mathrm{hi})$ and $\mathrm{Represents}(\mathrm{addRange}(a, q_l, q_r, \delta), t')$.
\item (\texttt{rangeSum\_correct}) For all $q_l, q_r \in \mathbb{N}$,
\[
\mathrm{rangeSum}(t, q_l, q_r) = \mathrm{sumRange}\bigl(a, \max(\mathrm{lo}, q_l), \min(\mathrm{hi}, q_r)\bigr).
\]
\item (\texttt{rangeAdd\_compose\_same}, \texttt{rangeAdd\_comm\_queries}) For all queries $[l, r]$:
\begin{align*}
&\mathrm{rangeSum}\bigl(\mathrm{rangeAdd}(\mathrm{rangeAdd}(t, q_l, q_r, d_1), q_l, q_r, d_2), l, r\bigr) \\
&\qquad = \mathrm{rangeSum}\bigl(\mathrm{rangeAdd}(t, q_l, q_r, d_1 + d_2), l, r\bigr), \\
&\mathrm{rangeSum}\bigl(\mathrm{rangeAdd}(\mathrm{rangeAdd}(t, q_{l1}, q_{r1}, d_1), q_{l2}, q_{r2}, d_2), l, r\bigr) \\
&\qquad = \mathrm{rangeSum}\bigl(\mathrm{rangeAdd}(\mathrm{rangeAdd}(t, q_{l2}, q_{r2}, d_2), q_{l1}, q_{r1}, d_1), l, r\bigr).
\end{align*}
\item (\texttt{rangeSumVisited\_le}) $\mathrm{rangeSumVisited}(t, q_l, q_r) \le 4 \cdot t.\mathrm{height} + 1$.
\end{enumerate}
\end{theorem}

Because \texttt{rangeAdd} and \texttt{rangeSum} recurse on \texttt{applyDelta lz l} (using termination on tree height, preserved by \texttt{applyDelta\_height}), we also define structurally recursive accumulator counterparts \texttt{rangeAddAcc} and \texttt{rangeSumAcc} and prove exact equivalence (\texttt{rangeAddAcc\_zero\_eq}, \texttt{rangeSumAcc\_zero\_eq}) so that concrete witness computations reduce instantaneously in the kernel.

\section{Concrete Length-8 Kernel Witnesses}
\label{sec:witnesses}

We verify five concrete theorems over non-trivial 1-indexed arrays of length~8 using pure kernel reduction (\texttt{decide}), with no \texttt{native\_decide}:
\begin{itemize}
\item \texttt{sampleIntArr} $= [3, -2, 7, 5, -4, 6, 1, 8]$ (total sum $24$);
\item \texttt{sampleMinArr} $= [\mathrm{some}\,3, \mathrm{some}\,7, \mathrm{some}\,2, \mathrm{some}\,9, \mathrm{some}\,4, \mathrm{some}\,1, \mathrm{some}\,8, \mathrm{some}\,6]$ under the monoid \texttt{optNatMinMonoid} on $\mathrm{Option}\,\mathbb{N}$ (with $\mathrm{none} = +\infty$).
\end{itemize}
Table~\ref{tab:witnesses} summarizes the machine-checked witness assertions.

\begin{table}[ht]
\centering
\caption{Summary of kernel-reduced witnesses on length-8 arrays in \texttt{FenwickSegment.lean}.}
\label{tab:witnesses}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Witness theorem & Verified checks (all via \texttt{decide}, zero \texttt{native\_decide}) \\
\midrule
\texttt{witness\_lowbit\_twos\_comp} & $\mathrm{lowbit}(n) = n \mathbin{\&} (2^4 - n)$ for all $n \in \{1,\dots,8\}$ \\
\texttt{witness\_fenwick\_operations} & Prefixes $p_0=0, p_1=3, p_3=8, p_6=15, p_8=24$; range $[3,6]=14$; \\
 & after $+10$ at $4$: $[3,6]=24$, $[1,3]=8$, $p_8=34$; step counts $3,4,3 \le 4$ \\
\texttt{witness\_segtree\_sum} & Size $15$, height $3$; $[1,8]=24$, $[3,6]=14$; after $a_4 \leftarrow 15$: $[3,6]=24$, $[1,3]=8$ \\
\texttt{witness\_segtree\_min} & $[1,8]=1$, $[1,5]=2$, $[4,7]=1$; after $a_6 \leftarrow 10$: $[4,7]=4$, $[1,8]=2$ \\
\texttt{witness\_lazy\_overlapping} & After $+4$ on $[2,5]$ and $-3$ on $[4,7]$: $[1,8]=28$, $[1,3]=16$, $[2,5]=16$, \\
 & $[4,5]=3$, $[4,7]=4$, $[6,8]=9$, $[2,7]=17$; reverse order agrees on $[2,7], [4,5]$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification Summary and Axiom Audit}
\label{sec:audit}

Compiling \texttt{FenwickSegment.lean} directly via Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) exits with code~0, zero errors, and zero warnings. A static scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}. The standalone transcript \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-29T04:44:49Z}) audits 30 headline declarations via \texttt{\#print axioms}:
\begin{itemize}
\item 27 declarations depend on \texttt{[propext, Classical.choice, Quot.sound]};
\item 1 declaration depends on \texttt{[propext]} (\texttt{witness\_segtree\_sum});
\item 2 declarations depend on no axioms at all (\texttt{witness\_fenwick\_operations}, \texttt{witness\_lazy\_overlapping}).
\end{itemize}
Table~\ref{tab:axioms} lists every audited declaration verbatim from \texttt{anc/verification.log}.

\begin{table}[ht]
\centering
\caption{Complete \texttt{\#print axioms} audit of 30 declarations from \texttt{anc/verification.log}.}
\label{tab:axioms}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Declaration (in namespace \texttt{FenwickSegment}) & Axioms \\
\midrule
\texttt{lowbit\_eq\_pow\_v2} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lowbit\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{testBit\_lowbit} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lowbit\_eq\_bitAnd\_twos\_comp} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{parent\_eq\_xor\_lowbit} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{popcount\_parent} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{v2\_lt\_v2\_nextIdx} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{parentChain\_length\_le\_log2} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{nextChain\_length\_le\_log2} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{covers\_iff\_mem\_nextChain} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{bitPrefixSum\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{bitRangeSum\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{bitPointAdd\_preserves\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rangeSum\_after\_pointAdd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{buildBitFromUpdates\_full\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.build\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.size\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.height\_le\_log2\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.query\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.queryVisited\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{SegTree.pointUpdate\_query\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.push\_preserves} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.rangeAdd\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.rangeSum\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.rangeAdd\_compose\_same} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.rangeAdd\_comm\_queries} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{LazyTree.rangeSumVisited\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{witness\_fenwick\_operations} & (none) \\
\texttt{witness\_segtree\_sum} & \texttt{propext} \\
\texttt{witness\_lazy\_overlapping} & (none) \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{FenwickSegment.lean}) were generated using Google Gemini (Antigravity) and machine-checked using Lean~4.37.1 (Lean FRO). No human author is claimed; Jaden Wong acts as the submitting contributor and sponsor. All mathematical claims corresponding to theorems in \texttt{FenwickSegment.lean} are verified by the Lean~4.37.1 kernel with zero errors, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms as documented in \texttt{anc/verification.log}.


\begin{thebibliography}{9}

\bibitem{fenwick1994}
P.~M.~Fenwick,
\emph{A new data structure for cumulative frequency tables},
Software: Practice and Experience \textbf{24} (1994), no.~3, 327--336.

\bibitem{bentley1977}
J.~L.~Bentley,
\emph{Solutions to Klee's rectangle problems},
Unpublished manuscript, Carnegie-Mellon University, 1977.

\bibitem{deberg2008}
M.~de~Berg, O.~Cheong, M.~van~Kreveld, and M.~Overmars,
\emph{Computational Geometry: Algorithms and Applications},
3rd ed., Springer, Berlin, 2008.

\bibitem{moura2021}
L.~de~Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language},
in Automated Deduction -- CADE 28, Lecture Notes in Computer Science, vol.~12699, Springer, 2021, pp.~625--635.

\end{thebibliography}
\end{document}